\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hmargin=26mm,vmargin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\ZZ}{\mathbb Z}

\newcommand{\X}{\mathcal X}
\newcommand{\K}{\mathcal K}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\Cx}{\mathbb C^\times}
\newcommand{\BL}{\mathrm{BL}}
\newcommand{\Id}{\mathrm I}
\title{Periodic rigidity and a fourth-root transition\\in inverse Stieltjes sampling}
\author{An Ju}
\date{January 3, 2027\\\small AI-generated research manuscript; independently AI-checked, not human peer-reviewed}
\begin{document}
\maketitle
\begin{abstract}
For positive periodic inverse Stieltjes ratios, membership
reduces to a cone generated by one circle of phases.
Its boundary is exactly the locus of unique representation
among \emph{all} positive measures, without a scaling
hypothesis on the competitor. Apart from a pole at zero,
the unique measure occupies $N$ geometric orbits with
$2N\le p$ for a period $p$. At $2N=p$ the optimal
uniform stability exponent for bounded Lipschitz tests on
individual annuli drops from $1/2$ to $1/4$. For twice
differentiable tests it drops from $1$ to $1/2$. These rates
apply even to nonperiodic perturbations of the inverse ratios
and level multipliers, using moving annuli. The critical
loss comes from a simple zero of a matrix of values and first
derivatives. A localized split corrected on the entire chain
realizes the loss.
\end{abstract}

\section{The problem}
Fix $1<b\le B<\infty$ and $J=[b,B]$. For $\lambda\in J^\ZZ$
and $0<u_i<1$ put
\[
  Y_0=S_0=1,\qquad Y_{i+1}=\lambda_iY_i,\qquad
                              S_{i+1}=u_iS_i.
\]
A representation is a positive Borel measure on $[0,\infty)$
with
\begin{equation}\label{eq:sample}
 H_\nu(s)=\int_{[0,\infty)}\frac{d\nu(y)}{s+y},
 \qquad H_\nu(S_i)=Y_i\quad(i\in\ZZ).
\end{equation}
The normalization at $s=1$ fixes the weighted total mass.
Let $\K$ be the product closure in $\X=(J\times[0,1])^\ZZ$
of the inverse data obtained from finite sums of positive
poles including a pole at zero: solve for $S_i$ and record
successive ratios. Scale the argument to set $S_0=1$.
Use \emph{relative sup} interior and boundary in $\X$,
not the product topology, for stability.

Suppose $(\lambda,u)$ has period $p\ge1$, not necessarily
least. We have $u_i\le1/\lambda_i$ on $\K$ by monotonicity
of $sH_\nu(s)$. Restrict to this range and put
\[
 q=S_p,\qquad \Lambda=Y_p,\qquad \rho=q\Lambda .
\]
If $\rho=1$ every ratio is $1/\lambda_i$, and we have a
boundary point with unique representation $\delta_0$:
equality at two nodes for $sH_\nu(s)$ forces support at zero.
In the sequel assume
\[
                         0<q<\rho<1 .
\]
Here and below a phase is a positive number modulo $q^\ZZ$.

\begin{theorem}[Determinacy]\label{thm:main}
Write $Y=(Y_0,\ldots,Y_{p-1})$. Define the cone $C\subset
\mathbb R^p$ generated by
\begin{equation}\label{eq:curve}
 V_i(t)=\sum_{n\in\ZZ}T_i(n,t),\qquad
 T_i(n,t)=\frac{\rho^n}{S_i+q^n t}\quad(t>0,\ 0\le i<p).
\end{equation}
Admissibility in $\K$, existence in \eqref{eq:sample} and
$Y\in C$ are equivalent. For admissible data the following
are equivalent:
\begin{enumerate}
\item the array is on the sup boundary of $\K$;
\item $Y$ lies on the boundary of $C$;
\item there is just one representing measure.
\end{enumerate}
On this boundary the measure has the form
\begin{equation}\label{eq:train}
        \nu_*=\sum_{\ell=1}^N m_\ell
                  \sum_{j\in\ZZ}\rho^j\delta_{q^j t_\ell},
       \qquad m_\ell>0,\quad 1\le 2N\le p
\end{equation}
with distinct phases. Conversely such a representation
implies boundary if $2N<p$, and for $2N=p$ it does so
exactly when
\begin{equation}\label{eq:product}
 \frac{\prod_\ell t_\ell^2}{\prod_{i=0}^{p-1} S_i}
                         \in\rho^{-1} q^\ZZ .
\end{equation}
In the interior there are infinitely many representations
with strictly positive smooth densities on $(0,\infty)$.
\end{theorem}

There is no finite-sample explanation of this uniqueness.
Every finite set of samples of \eqref{eq:train} is interior
in its ordinary cone of sample vectors at those nodes. Indeed,
a supporting functional would give a nonnegative rational
function $\sum c_i/(S_i+y)$ vanishing on an infinite set.
It must be zero, hence all coefficients vanish. One may use
the closed sample cone allowing a constant term, as in
\cite[Section 2]{MC}; adding the constant does not change the
interior by density and convexity.

\paragraph{Stability norms.}
Choose $a>0$ with $a$ not a support phase of \eqref{eq:train},
and take representatives in $(a,a/q)$. On the chart
$I=[a,a/q)$ put
\[
 \mu_j(E)=\rho^{-j}\nu(q^j E),\qquad
 \mu_*=\sum_\ell m_\ell\delta_{t_\ell}.
\]
Use norms on differences of measures given by the supremum of
absolute pairings with functions of norm at most one:
$\BL$ uses the maximum of sup norm and Lipschitz constant;
$C^2$ uses the maximum of the sup norms through derivative
two, on the closed chart. Denote the dual norms by
$\|\cdot\|_{\BL^*},\|\cdot\|_{2,*}$.

\begin{theorem}[Optimal local stability]\label{thm:stable}
Fix boundary data as above with $\rho<1$ and their occupied
phases. Suppose a positive $\nu$ satisfies
\[
  \sup_{k\in\ZZ,\ 0\le i<p}
     \left|\Lambda^{-k} H_\nu(q^k S_i)-Y_i\right|\le\epsilon .
\]
For all sufficiently small $\epsilon>0$,
\[
\begin{array}{c|cc}
 &\sup_j\|\mu_j-\mu_*\|_{\BL^*}&
   \sup_j\|\mu_j-\mu_*\|_{2,*}\\ \hline
 2N<p & O(\epsilon^{1/2}) & O(\epsilon)\\
 2N=p & O(\epsilon^{1/4}) & O(\epsilon^{1/2})
\end{array}
\]
Each order is optimal at each fixed boundary template of
the indicated kind. The same holds for sup perturbations
of $(\lambda,u)$ with the annular coordinates of
Section~\ref{sec:moving}. Constants may depend on the
template and cut. No periodicity of the perturbations is
assumed.
\end{theorem}

\paragraph{Context.}
For approximate Stieltjes reconstruction from complex samples
see \cite{Gr}; for discrete scaling in the related Bernstein
setting see \cite{KL}. Theta quotients and elliptic Cauchy
determinants are classical \cite{Sp}. Convex and secant
geometry of real elliptic curves has a substantial literature;
see for example \cite{KS}. We use elementary multiplicative
divisor arguments and do not claim a new elliptic determinant
or a priority result. The issue here is passing from a
one-period supporting functional to determinacy and sharp
error bounds for \emph{unrestricted} annular measures.
Averaging over dilations by itself cannot exclude a defect
on one annulus.

\section{Folding and interior}
For positive data as here, membership in $\K$ is equivalent
to \eqref{eq:sample}. By \cite[Lemma 2.1]{MC}, every finite
interval of nodes of an admissible array admits a fit by poles
with a possible nonnegative constant. On intervals containing
zero these are probabilities on $[0,\infty]$ after weighting
by $(1+y)^{-1}$ and placing the constant at infinity.
The kernels $(1+y)/(S_i+y)$ are continuous there.
Compactness gives a joint fit. The constant vanishes since
$Y_{-kp}\to0$ as $k\to+\infty$. Conversely any representation
gives the finite cone tests by integration. This argument
applies also to nearby nonperiodic data whose ratios are
strictly positive and whose levels tend to zero to the left.

More generally take any positive vector of prescribed phase
values $Y$ repeated with factor $\Lambda$, without requiring
the induced multipliers to stay in $J$. A fit has no atom at
zero since $q^k H_\nu(q^k)=\rho^k Y_0\to0$. Its annular
measures have masses at most $(1+a/q)Y_0$ from the sample
at $q^j$. The sample equations become
\begin{equation}\label{eq:convolution}
   \sum_n\int T_i(n,t)\,d\mu_{k+n}(t)=Y_i .
\end{equation}
Indeed the mass on annulus $k+n$ gains a factor $\rho^{k+n}$
and the denominator a factor $q^k$. The kernels and their
first three $t$-derivatives are $O(e^{-\beta |n|})$ uniformly
on the closed chart for some $\beta>0$: use $\rho^n/S_i$
for $n\ge0$, $\Lambda^n/a$ for $n<0$ and
$q^n/(S_i+q^nt)\le1/a$.

Average \eqref{eq:convolution} over $|k|\le M$ and replace
the shifted average of measures by the unshifted one.
The error tends to zero because at most $2|n|$ end terms
differ. A weak limit on the closed chart represents $Y$ as
an integral of $V$. The two endpoints give the same ray,
since $V(qt)=\rho^{-1}V(t)$. The cone is closed by compactness
and strict positivity on that chart. Conversely a conic
combination gives \eqref{eq:convolution} by repeating the same
atomic measure at all indices, after folding the right endpoint
to the left with weight multiplied by $\rho$. The resulting
\eqref{eq:train} (at this stage with at most $p$ phases by
Carath\'eodory) converges in the required weighted sense.
Full dimension follows from the distinct simple pole orbits
of the $V_i$ as meromorphic functions, detailed below.

To compare interiors, recall the vertical margin criterion of
\cite[Theorem 1.1]{MC}. An array is sup interior exactly when
there is a fixed positive relative error box around its levels
that fits at its prescribed nodes on \emph{every} finite
interval, using the closed pole cone. Thus sup interior lets
us perturb all $p$ phase values independently, repeating the
errors each period. The same compactness argument, now with
total weighted mass the perturbed zeroth value, supplies a
joint fit and hence interior in $C$.

Conversely let $Y$ be interior in $C$ and put
$\alpha=\log\Lambda/\log(1/q)\in(0,1)$. Subtract a small
positive multiple of the phase vector of $s^{-\alpha}$,
retaining interior. This power is a Stieltjes transform
with density proportional to $y^{-\alpha}$ by scaling;
its samples repeat with factor $\Lambda$. Its own finite
sample boxes have a common positive margin: the multipliers
$u_i^{-\alpha}$ lie in a compact subinterval of $(1,\infty)$
and the ratios are the $1/\alpha$ powers of the inverse
ratios for $1/s$ at those multipliers. Apply
\cite[Proposition 5.1]{MC}; when $1/\alpha>2$, first
take the power $1/(2\alpha)$, which preserves membership
by \cite[Section 2]{UI}, then square. Its levels and the
original levels have uniformly bounded positive quotients in
both directions by periodicity. Adding a residual fit proves
the required common box condition.

Finally the cone of vectors from smooth nonnegative densities
compactly supported in $(a,a/q)$ is convex and dense in $C$
by approximating point masses. It contains the interior:
approximate the vertices of a small enclosing simplex.
Use this for the residual vector and repeat the bumps at
all scales. Restoring the power term gives a strictly positive
smooth density. One can perturb it on $p+1$ disjoint small
intervals inside the chart by a nontrivial linear combination
of bumps with zero $V$-integral, repeated at all scales.
Small multiples preserve positivity because the power term
scales by the same mass factor $\rho$.

\section{Positive phases and supporting divisors}
The series for $V_i(t)$ extends meromorphically to $\Cx$,
normally on compact sets off the poles. The two tails have
geometric bounds there, by dominance of $S_i$ or $q^nt$.
The simple poles lie on the orbit of $-S_i$, distinct for
the $p$ indices since $1=S_0>\cdots>S_{p-1}>q$.
In particular the components are linearly independent.
All have multiplier $\rho^{-1}$ under $t\mapsto qt$.

We record the divisor facts used twice below. A nonzero
meromorphic $f$ on $\Cx$ with $f(qt)=D f(t)$, $D\ne0$,
has equally many zeros and poles modulo $q^\ZZ$, counted
with multiplicity. Apply the argument principle between two
circles with radii in ratio $q$, avoiding the divisor: the
logarithmic derivative integrals cancel. If the zeros are
$z_j$ and poles $w_j$ modulo scaling, then
\begin{equation}\label{eq:div}
                   \prod_j z_j/\prod_j w_j\in D q^\ZZ.
\end{equation}
Indeed
\[
 \Theta(t)=\prod_{n\ge0}(1-q^nt)(1-q^{n+1}/t),\qquad
                       \Theta(qt)=-t^{-1}\Theta(t)
\]
has simple zeros on $q^\ZZ$ and no others by normal convergence
of the tails. Divide $f$ by the corresponding quotient of
products of $\Theta(t/z_j)$ and $\Theta(t/w_j)$. The remaining
holomorphic function has constant multiplier and so is a
monomial times a constant by its Laurent series. This proves
\eqref{eq:div} and the converse construction.

Let $0\ne Y\in\partial C$, represented by distinct phases
$t_\ell$ with positive weights. Some nonzero $c$ gives
$F=c\cdot V\ge0$ on the positive axis and $c\cdot Y=0$.
The occupied phases are zeros, of even multiplicity.
Thus $2N\le p$. Equality forces exactly the listed double
zeros, all $p$ poles, and \eqref{eq:product} by \eqref{eq:div}.

Conversely, in either allowed case there is a supporting
$F$ having exactly these positive zeros, all double.
Use the $p$ poles $-S_i$ and the indicated double zeros.
If $2N<p$ add $p-2N$ negative zeros, choosing their magnitudes
so the product quotient is $\rho^{-1}$; the signs match.
Cancellations at negative poles do no harm. If $2N=p$ use
\eqref{eq:product}. The theta quotient times a suitable
integer power of $t$ has the required multiplier; choose its
sign positive off the designated phases on the positive axis.
It is a real linear combination of the $V_i$: match the
simple residues at $-S_i$, hence on all their orbits, and the
holomorphic difference vanishes since
$1<\rho^{-1}<q^{-1}$. This proves the converse, including
the necessity of the product condition for boundary at equality.

Use this last choice of $F$ from now on. Choose the chart
boundary away from all the designated phases and, when needed,
enlarge the closed chart a little to the right, still avoiding
any additional zeros. Denote the resulting compact interval
by $I_0$. For $P=\{t_1,\ldots,t_N\}$,
\begin{equation}\label{eq:quad}
        F(t)\asymp \dist(t,P)^2\qquad (t\in I_0).
\end{equation}
We must still exclude fits that are not repetitions of one
measure. The quantitative argument below will do this including
at equality in the phase count.

\section{The value and derivative matrices}
For $|z|$ in a neighborhood of one define the analytic matrices
\[
 A_{i\ell}(z)=\sum_n z^n T_i(n,t_\ell),\qquad
 J(z)=[A(z),A_1(z)],\quad
 (A_1)_{i\ell}(z)=\sum_n z^n\partial_t T_i(n,t_\ell).
\]
Here $J(z)$ denotes a matrix, distinct from the multiplier
interval $J$. Write $U$ for the forward shift, $(Uv)_k=v_{k+1}$.
An analytic matrix on an annulus containing the unit circle
acts by its Laurent series in $U$ on bounded bilateral vectors;
Cauchy estimates give exponentially decaying coefficients.
Products compose by absolute convergence.

\begin{lemma}\label{lem:symbol}
$A$ has an analytic left inverse near the unit circle. So
does $J$ if $2N<p$. If $2N=p$ and \eqref{eq:product} holds,
$\det J$ has just one zero on that circle, simple at one.
Thus in this case there is an analytic matrix $B$ near the
circle with
\[
              BJ=JB=(z-1)\Id .
\]
All these inverses or regularized inverses may be taken
with real Laurent coefficients.
\end{lemma}
\begin{proof}
For a vector $d=(d_0,d_1)$ form the meromorphic function
of $s\in\Cx$
\[
 G_z(s;d)=\sum_\ell
 \left.(d_{0\ell}+d_{1\ell}\partial_t)
             \sum_{n\in\ZZ}\frac{(\rho z)^n}{s+q^n t}
                  \right|_{t=t_\ell}.
\]
Normal convergence off poles also holds locally in $z$
for $\Lambda^{-1}<|z|<\rho^{-1}$. Its multiplier under
$s\mapsto qs$ is $\Lambda z$. Nonzero $d$ gives a nonzero
function by the principal parts at $-t_\ell$.
If $J(z)d=0$ there are at least $p$ distinct zero orbits
from the samples; there are at most $2N$ poles counting
multiplicities, at most $N$ if $d_1=0$. This proves full
column rank in both strict cases. For either real-coefficient
matrix $M$ of full column rank on the circle take the left
inverse
\[
       (M^\sharp M)^{-1}M^\sharp,\qquad
                       M^\sharp(z)=M(1/z)^{\mathsf T}.
\]
On the circle the product is positive definite; shrink the
annulus by compactness.

In the equality case all poles must be double and all sample
zeros simple with no other zeros. Then \eqref{eq:div} requires
$\prod S_i/\prod t_\ell^2\in\Lambda z q^\ZZ$. Since
$\rho=q\Lambda$, \eqref{eq:product} forces $z=1$ on the unit
circle. At one the matrix is indeed singular by
$c^{\mathsf T}J(1)=0$, using the double zeros of $F$.
The kernel is one-dimensional: two such functions with the
same divisor have holomorphic $q$-periodic quotient and hence
are proportional.

Let $d$ span the kernel. If the determinant zero were not
simple, $J'(1)d$ would lie in the image of $J(1)$, as is seen
by using constant bases in which $J(1)$ has an identity block
and one zero row and column. Take $e$ with
$J'(1)d+J(1)e=0$ and put
\[
    G=G_1(\cdot;d),\qquad
    H=\left.\partial_z G_z(\cdot;d)\right|_{z=1}
                                  +G_1(\cdot;e).
\]
Then $H(qs)=\Lambda(H(s)+G(s))$. It vanishes at the
sample nodes and hence along their orbits. Its poles are at
most double, so $H/G$ is holomorphic on $\Cx$. But its value
at $qs$ minus its value at $s$ is one, contradicting the
constant Laurent coefficient. This proves simplicity.
Take $B=(z-1)J^{-1}$ with the removable singularity filled.
\end{proof}

\section{Localizing the supporting inequality}
We prove the upper estimates in Theorem~\ref{thm:stable}
directly for \emph{any} sequence of positive measures $\mu_j$
on $I_0$ of uniformly bounded mass with
\[
   d_k=\sum_n\int T(n,t)\,d\mu_{k+n}(t)-Y,\qquad
                      \sup_k |d_k|\le\epsilon .
\]
Use max norms for finite vectors. The original hypothesis
gives this condition: an atom at zero is excluded as before,
and the mass bound now uses $(1+a/q)(Y_0+\epsilon)$.
All constants below are uniform for a fixed mass bound.
Set $\sigma_j=\mu_j-\mu_*$,
\[
    E_j=\int F\,d\mu_j=\int F\,d\sigma_j\ge0 .
\]
The proof uses two levels of approximation near $P$.
Partition $I_0$ measurably by nearest phase, assigning ties
consistently. For each cell $\ell$ let $x_{j\ell}$ be its
mass minus $m_\ell$, and $y_{j\ell}$ the integral there of
$t-t_\ell$ against $\mu_j$. Write $v_j=(x_j,y_j)$.
By \eqref{eq:quad}, Cauchy--Schwarz and Taylor's formula,
\begin{align}
 |y_j|&\lesssim\sqrt{E_j},&
 \|\sigma_j\|_{\BL^*}&\lesssim |x_j|+\sqrt{E_j},&
 \|\sigma_j\|_{2,*}&\lesssim |v_j|+E_j .\label{eq:test}
\end{align}
Write $K_n=e^{-\beta'|n|}$, decreasing $\beta'>0$ a finite
number of times to dominate exponential convolutions and
polynomial factors. Use $(K*f)_j=\sum_n K_n f_{j+n}$.
Expanding through order zero and order one respectively gives
\begin{equation}\label{eq:jets}
 \begin{split}
 |(A(U)x)_k-d_k|&\lesssim(K*\sqrt E)_k,\\
 |(J(U)v)_k-d_k|&\lesssim(K*E)_k .
 \end{split}
\end{equation}
Indeed the kernel derivatives on the chart are geometrically
bounded, and the integrated squared distance is $O(E_j)$.
Applying Lemma~\ref{lem:symbol} gives
\begin{equation}\label{eq:invert}
 \begin{aligned}
 |x_j|&\lesssim\epsilon+(K*\sqrt E)_j,\\
 |v_j|&\lesssim\epsilon+(K*E)_j &&(2N<p),\\
 |v_{j+1}-v_j|&\lesssim\epsilon+(K*E)_j &&(2N=p).
 \end{aligned}
\end{equation}

\paragraph{The flux identity.}
Fix a center $l$ and $w_j=e^{-\eta|j-l|}$ with $\eta>0$
small. Write $W=\sum w_j\asymp1/\eta$ and $X=\sum w_j E_j$.
For $a(n,j)=\int c\cdot T(n,t)\,d\sigma_j(t)$ we have
\begin{equation}\label{eq:flux}
       X=\sum_k w_k c\cdot d_k+
                      \sum_{j,n}(w_j-w_{j-n})a(n,j).
\end{equation}
This follows by absolute summation and $c\cdot Y=0$;
subtracting the reference \emph{before} estimating the last
sum is important. By the same Taylor bounds as in
\eqref{eq:test},
\[
 |a(n,j)|\lesssim K_n
      \min\{|x_j|+\sqrt{E_j},\,|v_j|+E_j\}.
\]
We have $|w_j-w_{j-n}|\le\eta |n|e^{\eta|n|}w_j$
and $\sum w_j(K*f)_j\lesssim\sum w_j f_j$ for nonnegative
$f$, uniformly for small $\eta$. In the strict case use the
second estimate for $a$ and the bound on $v$:
\[
              X\lesssim\epsilon W+\eta X .
\]
Fix $\eta$ small enough to absorb the last term.
Then $E_l\le X\lesssim\epsilon$ uniformly in $l$.
Equations \eqref{eq:invert} and \eqref{eq:test} prove
the first row of the theorem.

At equality use instead the first bound for $a$:
\begin{equation}\label{eq:absorb}
 X\lesssim\epsilon W+\eta\sum_j w_j\sqrt{E_j},
       \qquad X\lesssim(\epsilon+\eta^2)W .
\end{equation}
The second estimate follows by Cauchy--Schwarz and absorption
of $X/2$. Take $\eta=\sqrt\epsilon$.
We obtain $E_l\lesssim\sqrt\epsilon$ and the asserted
$\BL^*$ estimate by the first line of \eqref{eq:invert}.

\paragraph{The missing derivative estimate.}
A sup bound on $E$ alone would lose another square root for
the smooth tests. Keep the weighted estimate $X\lesssim\eta$.
The first and last lines of \eqref{eq:invert} give
\begin{equation}\label{eq:variation}
 \sum_j w_j |v_j|^2\lesssim \epsilon^2 W+X\lesssim\eta,
 \qquad \sum_j w_j|v_{j+1}-v_j|\lesssim\epsilon W+X
                                                   \lesssim\eta .
\end{equation}
For the first use $|y_j|^2\lesssim E_j$ and
$(K*\sqrt E)^2\lesssim K*E$. On $l\le j\le l+1/\eta$,
the weights are bounded below by $e^{-1}$. Some $v_j$
therefore has size $O(\eta)$ and the total variation back
to $l$ is also $O(\eta)$. Now \eqref{eq:test} yields the
claimed $C^2$ estimate.

In particular an exact fit obeys these estimates for every
small positive $\epsilon$, so every annular measure must equal
$\mu_*$. This completes Theorem~\ref{thm:main}; the quantitative
argument does not assume uniqueness. It also shows that
the occupied phases of a supporting representation are
intrinsic. Alternatively the corresponding columns of
$V$ are independent by Lemma~\ref{lem:symbol} at one, so the
exposed face cut out by the constructed $F$ is simplicial.

\begin{corollary}[Summable errors]\label{cor:sum}
For uniformly bounded annular masses as above, if
$\sum_k |d_k|<\infty$ then
\[
                \sum_j E_j=\sum_k c\cdot d_k,\qquad
                \sum_j\|\sigma_j\|_{\BL^*}^2<\infty .
\]
\end{corollary}
\begin{proof}
In the first bound of \eqref{eq:invert} replace $\epsilon$
by $(K*|d|)_j$. Thus in \eqref{eq:flux} the first term is
bounded by a constant times $\|d\|_1$ and the second by
$O(\eta\|d\|_1+\eta\sqrt{WX})$. Absorption gives a uniform
bound for $X$ as $\eta\downarrow0$, so the second term tends
to zero. Pass to the limit by monotone and dominated convergence.
The norm sum follows from \eqref{eq:test} and convolution with
an absolutely summable kernel.
\end{proof}

\section{Sharpness by a corrected split}
Choose one occupied phase, say $t_1$, on annulus zero. Split
its mass equally between $t_1-h$ and $t_1+h$ for small $h>0$.
All other masses are initially unchanged. The resulting error
$D_k$ in the normalized sample equation satisfies
\[
                    |D_k|\lesssim h^2 K_k
\]
by symmetry and the kernel derivative bounds. A fixed Lipschitz
test equal to $|t-t_1|$ near this phase and vanishing near
the others detects a change of order $h$ on annulus zero.
A smooth test equal to $(t-t_1)^2$ there detects order $h^2$.
One may rescale either test to unit norm. This proves
optimality when $2N<p$.

At $2N=p$ we can cancel the entire first response using a
\emph{bounded}, not necessarily decaying, change of weights
and centers. Set
\[
       w_k=-\sum_{i<k}D_i,\qquad (\xi,\zeta)=B(U)w .
\]
Then $J(U)(\xi,\zeta)=-D$ and both corrections have sup
norm $O(h^2)$ by Lemma~\ref{lem:symbol}. At every $j,\ell$
replace the reference mass by $m_\ell+\xi_{j\ell}$ and its
center by
\[
                   t_\ell+\frac{\zeta_{j\ell}}{m_\ell+\xi_{j\ell}} .
\]
At the chosen site retain the symmetric split of width $h$
about this \emph{new} center. All masses are positive and all
sites stay strictly inside the chart for small $h$.

For one kernel $f=T_i(n,\cdot)$, write $f_h(t)$ for the
symmetric average at $t\pm h$, and use $f_0=f$ at unsplit
sites. Taylor expansion gives, with $s=\zeta/(m+\xi)$,
\begin{equation}\label{eq:split}
  (m+\xi)f_h(t+s)=m f_h(t)+\xi f(t)+\zeta f'(t)
                                      +O(K_n h^4).
\end{equation}
Indeed $f_h-f$ and $f_h'-f'$ are $O(K_n h^2)$ by the first
three derivative bounds, and the translation remainder is
$O(K_n s^2)$. Thus after summation the error is uniformly
$O(h^4)$. The two tests retain changes bounded below by
positive multiples of $h$ and $h^2$: the displaced center
moves by $O(h^2)$, and the split still straddles $t_1$.
The annular data define an actual positive measure by putting
back the factors $\rho^j$; weighted integrability follows
from the geometric kernel bounds. This proves both lower
examples for the critical row. Taking $h$ proportional to
$\epsilon^{1/2}$ or $\epsilon^{1/4}$ respectively makes the
examples valid at every sufficiently small tolerance.

\section{Perturbing the inverse data}\label{sec:moving}
Assume the same fixed boundary template. Take any
$(\lambda',u')\in\K$ within sup distance $\epsilon$ of it.
For sufficiently small $\epsilon$ all ratios are positive.
Let $\nu'$ be \emph{any} representation at its normalized
levels and nodes, available by Section 2. Put
\[
 h_j=S'_{jp},\quad y_j=Y'_{jp},\quad
 q'_j=h_{j+1}/h_j,\quad L'_j=y_{j+1}/y_j .
\]
The factors $q'_j,L'_j,q'_jL'_j$ differ from $q,\Lambda,\rho$
by $O(\epsilon)$ uniformly; their accumulated products
need not be close. Use the moving annuli
\begin{equation}\label{eq:chart}
 \mu'_j(E)=\frac{\nu'(h_j E)}{h_j y_j},
       \qquad E\subset [a,a/q'_{j-1}).
\end{equation}
These are viewed on the common $I_0$ by zero extension. The
physical intervals $[a h_j,a h_{j-1})$ partition $(0,\infty)$.
The masses are uniformly bounded by the sample at $h_j$,
and no mass at zero is possible since $h_j y_j\to0$ to the
right.

At the $i$-th node of period block $k$, division by $y_k$
gives the kernel
\[
 T'_{i,k}(n,t)=
  \frac{h_{k+n}y_{k+n}/(h_ky_k)}
       {S'_{kp+i}/h_k+(h_{k+n}/h_k)t}
\]
against $\mu'_{k+n}$. Its ratio to $T_i(n,t)$ has absolute
logarithm $O((1+|n|)\epsilon)$: compare each product using
the uniform lower bounds on all template factors and compare
the two positive summands of the denominator separately.
Consequently
\[
     |T'_{i,k}(n,t)-T_i(n,t)|
               \lesssim \epsilon(1+|n|)e^{-\beta|n|/2}
\]
after decreasing the permissible tolerance. The target
$Y'_{kp+i}/y_k$ differs from $Y_i$ by $O(\epsilon)$. Thus
the fixed equations have error $O(\epsilon)$ and Section 5
applies to the moving charts. All rates are uniform in $j$.

To check optimality here, use the examples in Section 6
and keep the prescribed levels \emph{exactly}, changing their
inverse nodes. Write $\epsilon$ for the order of their
normalized sample errors. Each resulting transform $H$ has
all positive levels in its range by the sample bounds and
strict decrease. Its true inverse nodes $\widehat S_i$ satisfy
\begin{equation}\label{eq:roots}
                   \widehat S_i/S_i=1+O(\epsilon)
                       \quad\text{uniformly in }i .
\end{equation}
Indeed for $s=S_i$, $v=u_i$, kernel subtraction gives
\[
 -sH'(s)\ge v\big(H(vs)-H(s)\big)\gtrsim Y_i.
\]
Here $\min u_i>0$ and $\min\lambda_i>1$ by the fixed template;
the inequality follows termwise from
$v(1-v)(s+y)\le vs+y$. On $[s/2,2s]$ the logarithmic slope
$-tH'(t)$ remains comparable to its value at $s$ by the same
integral kernel. Bracketing the root proves \eqref{eq:roots}.
Thus the inverse data differ by $O(\epsilon)$ in sup norm.
They belong to $\K$ by finite sampling, with multipliers
unchanged even for singleton $J$. Normalizing $\widehat S_0$
to one rescales location and mass by the same factor and
does not change \eqref{eq:chart} when computed with the
corresponding physical nodes. On the chosen annulus the
chart locations and masses change by only $O(\epsilon)$,
and no atom crosses a cut because the phases are strictly
inside the chart. The Lipschitz test retains its lower bound.
For the quadratic test, even when $\epsilon$ is of order
$h^2$, the split still has half-width $h(1+O(\epsilon))$,
and the square averaged about any shifted center is at
least the squared half-width. This proves the sharpness
claimed for inverse data in Theorem~\ref{thm:stable}.

\section{Observable consequences}
\paragraph{Examples in both regimes.}
Take $q=1/16$, $\Lambda=4$, $p=2$, $S_0=1$, $S_1=1/4$,
one phase $t=1$ and a mass chosen so $H(1)=1$ in
\eqref{eq:train}. Then \eqref{eq:product} holds. For
$p=3$ take $q=2^{-20}$, $\Lambda=2^{10}$, nodes
$1,1/2,1/4$ and again just the phase one. This is the
strict regime. In each case use the multipliers given by
the actual levels: they exceed one, including the return
step, and range in a compact subinterval of $(1,\infty)$.
Neither example requires a zero ratio. In the first case the
derivative of the jet determinant at one lies between
$1/25$ and $9/200$ with the indicated row order. One exact
check, reproduced in \texttt{symbol.py}, sums the Laurent
terms for $S_i=\rho^i$ on $-12\le n\le12+i$. For either
column the omitted absolute sum is bounded by
$(1+1/S_i)\sum_{n>12}\rho^n$, and for its derivative insert
a factor $n$ in this bound. Expand the determinant derivative
using these four pairs of intervals. This particular numerical
check is not used for the general simple-zero assertion.

\paragraph{Tangent measures of a rounded clock.}
There is also a one-sided consequence, requiring only
asymptotic periodicity, not an error rate. For $h>0$, $P_0\ge0$
and a finite positive measure $\sigma$ on $[0,h]$ write
\[
 G(d)=P_0+\int \left\lceil\frac h{d+y}\right\rceil d\sigma(y),
      \qquad d_i=\inf\{d>0:G(d)\le Y_i\}\quad(i\ge0).
\]
Take the assumptions of \cite[Section 1]{ER}: full support,
no atom at $h$, divergent inverse first moment, and mass
$0<w<\min(1-P_0,b-1)$. Use the template multipliers for
the one-sided levels. If $d_{kp+i+1}/d_{kp+i}\to u_i$ for
each $0\le i<p$ with the boundary data of Theorem~\ref{thm:main},
then
\begin{equation}\label{eq:tangent}
 \frac{d\nu_k(t)}{1+t}\ \longrightarrow\
              \frac{d\nu_*(t)}{1+t}
 \quad\text{weakly on }[0,\infty],\qquad
 \nu_k(E)=\frac{h\,\sigma(d_{kp}E)}{d_{kp}Y_{kp}} .
\end{equation}
Indeed $G(d_i)\le Y_i\le G(d_i-)$, and both clock values
differ from $H_{h\sigma}(d_i)$ by at most $P_0+w$.
Thus the weighted masses tend to one. For every fixed
$j\in\ZZ$, the node $d_{kp+j}/d_{kp}$ tends to $S_j$
and the corresponding normalized sample tends to $Y_j$.
For nodes in a compact positive interval the weighted
kernels $(1+t)/(s+t)$ are jointly continuous up to infinity.
Every subsequential limit therefore gives a fit to the whole
bilateral data, with neither a constant term nor an atom
at zero by Section 2. Uniqueness identifies the limit.
This is a necessary tangent law, not a claim that all
boundary data can be realized exactly by rounded clocks.

\paragraph{Verification scope.}
The accompanying Lean modules cover finite rational
components of the flux argument, absorption, variation
bootstrap and split expansion. The programs check particular
theta products and matrix bounds and a finite-stencil
correction model. None replaces the analytic arguments for
the bilateral inverse, determinacy or sharpness.

\paragraph{Provenance and reproducibility.}
The mathematical arguments and text were generated primarily
by AI and checked by separate AI reviews. This is not human
peer review. The \href{https://github.com/JA20261201/MATH/tree/67bb920e8da35ee5a012d284cec676e4f9c7b0a3/publications/2027-01-03/groups/PeriodicRigidity}{versioned verification package}
includes the underlying research draft, Lean sources, a
manifest, replay instructions and three Python checks. It
covers selected proof components and examples, not the entire
paper. The mathematical text is unchanged from that draft.

\noindent\small References \cite{MC,ER,UI} are companion research manuscripts, not peer-reviewed publications.
\end{document}